\documentclass[11pt]{article}

\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{mleftright}
\usepackage{booktabs}
\usepackage{float}
\usepackage{xcolor}
\usepackage[authoryear]{natbib}
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=teal,urlcolor=magenta]{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{tikz}
\usepackage{nicefrac}
\usetikzlibrary{arrows.meta,calc,positioning}

\setlist[itemize]{leftmargin=1.6em,itemsep=0.25em,topsep=0.25em}
\setlist[enumerate]{leftmargin=1.8em,itemsep=0.25em,topsep=0.25em}
\allowdisplaybreaks
\usepackage[capitalize,noabbrev]{cleveref}

\usepackage{xcolor}
\definecolor{myOrange}{RGB}{235, 105, 92}
\definecolor{myMaroon}{RGB}{128, 0, 0}
\definecolor{maroon}{rgb}{0.5,0.0,0.0}
\definecolor{heavymaroon}{rgb}{0.3,0.0,0.0}

\definecolor{mygreen}{RGB}{160, 200, 140}

\usepackage{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=myOrange,
citecolor=myMaroon, filecolor=cyan,
urlcolor=mygreen,
hypertexnames=false
}

\makeatletter
\let\oldalglinenumber\alglinenumber
\renewcommand{\alglinenumber}[1]{%
  \protected@edef\@currentlabel{#1}%
  \oldalglinenumber{#1}%
}
\makeatother

\def\[#1\]{\begin{align*}#1\end{align*}}

\NewDocumentCommand{\numberthis}{om}{%
  \IfNoValueTF{#1}{%
    \refstepcounter{equation}\tag{\theequation}%
  }{%
    \tag{#1}%
  }%
  \label{#2}%
}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\newaliascnt{claim}{theorem}

\aliascntresetthe{claim}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{question}{theorem}
\newtheorem{question}[question]{Question}
\aliascntresetthe{question}

\theoremstyle{plain}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}

\newcommand{\R}{\mathbb{R}}

\newcommand{\eps}{\varepsilon}

\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\Gap}{\operatorname{Gap}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}

\numberwithin{equation}{section}

\theoremstyle{plain}

\newcommand{\repeatthmname}{}
\newtheorem*{repeatthminner}{\repeatthmname}
\newenvironment{repeatthm}[1]{%
  \renewcommand{\repeatthmname}{Theorem~\ref{#1}}%
  \begin{repeatthminner}%
}{%
  \end{repeatthminner}%
}

\newcommand{\repeatlemmaname}{}
\newtheorem*{repeatlemmainner}{\repeatlemmaname}

\newcommand{\repeatpropname}{}
\newtheorem*{repeatpropinner}{\repeatpropname}

\newcommand{\repeatcorollaryname}{}
\newtheorem*{repeatcorollaryinner}{\repeatcorollaryname}

\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi: \nolinkurl{#1}}}
\newcommand{\PPAD}{\mathsf{PPAD}}
\newcommand{\PLS}{\mathsf{PLS}}
\newcommand{\CLS}{\mathsf{CLS}}
\newcommand{\FP}{\mathsf{FP}}
\newcommand{\Tarski}{\mathsf{Tarski}}
\newcommand{\PC}{\mathsf{PureCircuit}}
\newcommand{\clip}[1]{\left[#1\right]_0^1}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\dist}{\mathcal{L}}
\newcommand{\mainstatement}{%
For every fixed rational $\alpha>0$, computing an $N^{-\alpha}$-approximate
normal-form correlated equilibrium of a two-player Bayesian game is
$\PPAD$-complete, even when the game is symmetric, the types are independent
and uniform, each player has two actions, and all payoffs are in $\{0,1\}$.
The same result holds for exact equilibrium. In both cases the output is
a list of pure strategy profiles and rational probabilities, subject to
any sufficiently large fixed polynomial bound on its encoding length.}

\title{The Complexity of Normal-Form Correlated Equilibria\\in Extensive-Form and Bayesian Games}

\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We study the complexity of computing a normal-form correlated equilibrium
of a Bayesian game. In this equilibrium notion, each player receives a
recommendation specifying an action for every possible type and may
deviate as a function of the entire recommendation.
For two players with $n$ types and two actions each, there always exists
an exact equilibrium supported on at most $(n+1)^2$ pure strategy profiles.
Can we efficiently find one if we allow an arbitrarily large polynomial
support?

We show that this problem is $\PPAD$-complete, even for symmetric games
with independent uniform types and zero-one payoffs. The result holds for
every inverse-polynomial bound on the expected gain from deviating.
Consequently, there is no fully polynomial-time approximation scheme
unless every problem in $\PPAD$ can be solved in polynomial time. More generally,
our reduction recovers a solution to a
$\PPAD$-complete problem from a single recommendation to one player with
probability at least $3/4$ whenever the mutual information between the
two recommendations is at most a prescribed constant times the logarithm of
the game size. We use this property to prove hardness for succinctly
represented equilibria and for computing sequences of play with small
polytope swap regret.
\end{abstract}

\section*{Acknowledgements}

Contributed by Constantinos Daskalakis, Gabriele Farina, Ashkan Soleymani, Brian Hu Zhang, and Weiqiang Zheng. 

This manuscript was entirely generated by GPT Astra (a combination of 6.1, 6.2, 6.3), over the course of several months of interactive conversations. We (the listed contributors) are working on gaining a human understanding of the proof, and intend to post a more polished version soon.

\newpage

\section{Introduction}\label{sec:intro}

One of the main computational advantages of correlated equilibrium
\citep{aumann,hart} over Nash equilibrium \citep{nash} is that a correlated
equilibrium of a two-player matrix game can be computed in polynomial time
by linear programming, whereas computing a Nash equilibrium is
$\PPAD$-complete \citep{cdt}. How much of this advantage carries over to
games of incomplete information?

Consider a two-player Bayesian game in which each player has $n$ possible
types and two actions, say $0$ and $1$. The types are drawn independently
and uniformly at random. Each player observes her own type and chooses an
action. The payoff of each player depends on both types and both actions.
A pure strategy in this game is simply a string of $n$ bits, specifying
which action the player takes for each of her possible types.

A \emph{normal-form correlated equilibrium} (NFCE) is a correlated
equilibrium of the resulting $2^n\times 2^n$ matrix game. More precisely,
a mediator draws a pair of pure strategies independently of the realized
types and privately recommends to each player her strategy. Each player
can use all $n$ bits of her recommendation to decide how to play, even
though only one of the bits will determine her action if she follows the
recommendation. In an $\eps$-approximate NFCE, no player can increase
her expected payoff by more than $\eps$ by applying any function to her
recommended strategy.

The linear program for correlated equilibrium now has $4^n$ variables,
whereas the payoff tables of the Bayesian game have only $O(n^2)$ entries.
One might wonder whether the difficulty is simply that describing an
equilibrium takes exponential space. In fact, there always exists an exact equilibrium
with a short description. Take a Bayesian Nash equilibrium and let $x_i$
denote the probability that the first player takes action $1$ at type $i$.
Draw a single number $r$ uniformly from $[0,1]$, and play $1$ at all
types $i$ for which $x_i>r$. This gives the prescribed probability at each
type using at most $n+1$ pure strategies. Doing the same independently
for the second player gives an exact NFCE supported on at most $(n+1)^2$
pure strategy profiles. Indeed, neither recommendation conveys any
information about the opponent, and each action used with positive
probability remains optimal at its type against the same opposing
action probabilities. This leads to the following question.

\begin{question}
Can we compute a normal-form correlated equilibrium in polynomial time
if we are free to output any polynomial number of pure strategy profiles?
\end{question}

The freedom to choose the support size is important here. For example,
suppose we could show that finding an equilibrium supported on at most
$(n+1)^2$ profiles is hard. This would still leave open the possibility
of a polynomial-time algorithm that always returns an equilibrium
supported on $n^3$ profiles.

\subsection{Our Results}

We answer the above question in the negative, assuming $\PPAD\not\subseteq
\FP$. Throughout, $N$ denotes the bit length of the explicit description
of the Bayesian game. We use $\PPAD\subseteq\FP$ to mean that every
search problem in $\PPAD$ has a deterministic polynomial-time algorithm.

\begin{theorem}\label{thm:main}
\mainstatement
\end{theorem}

In particular, the accuracy in \Cref{thm:main} can be fixed before
specifying the polynomial bound on the output length. The reduction
may depend on that bound. To see why this suffices, consider any
polynomial-time algorithm that prints a list. Its running time already
gives a fixed polynomial bound on the length of the list it prints.
We can apply the theorem with this bound, enlarged if necessary to
accommodate the equilibrium in the proof of membership.

\begin{corollary}[No FPTAS]\label{cor:fptas}
Unless $\PPAD\subseteq\FP$, there is no deterministic fully polynomial-time
approximation scheme for computing a normal-form correlated equilibrium,
even in the games of \Cref{thm:main}. That is, no algorithm can always
output a list describing an $\eps$-approximate NFCE in time polynomial
in $N$ and $1/\eps$.
\end{corollary}
\begin{proof}
Set $\eps=1/N$. Both the running time and the output length would be
polynomial in $N$. Apply \Cref{thm:main} with $\alpha=1$.
\end{proof}

\citet[Appendix G.2, following Proposition G.8]{fujii} asks whether a
strategic-form correlated equilibrium, which is the NFCE considered
here, can be approximated in time polynomial in the game parameters
and $1/\eps$ given access to the utility functions. \Cref{cor:fptas}
gives a conditional negative answer for explicit lists even when the
entire payoff table is supplied.

For every \emph{fixed} $\eps>0$, polynomial-time algorithms are known
\citep{dagan,peng,chen}. For completeness, we give a direct proof for symmetric games with
two actions and independent uniform types. It uses sampling and a linear program and finds
an approximate Bayesian Nash equilibrium in time $N^{O(1/\eps^2)}$
(\Cref{prop:ptas}).

\paragraph{How much of an equilibrium do we need to see?}
An algorithm that outputs a list provides the probability of every
profile in the support. Our reduction does not use these probabilities.
In fact, it does not even use the recommended strategy of the second
player. Let $A$ and $B$ be the two random recommendations and let
$I(A;B)$ denote their mutual information in bits. The following is an
informal version of \Cref{thm:decode}.

\begin{quote}
For every fixed positive integer $c$, we can reduce the circuit labeling
problem $\PC$ to a game in which, for every $N^{-\alpha}$-approximate
NFCE with $I(A;B)\le c\log N$, one draw of $A$ suffices to recover a
valid labeling with probability greater than $3/4$.
\end{quote}

A distribution on at most $N^c$ profiles satisfies this condition.
In this case we simply try every listed strategy of Alice and check
the labeling. At least one succeeds. The information bound also holds
for a mixture of $N^c$ product distributions, even if each product
distribution has full support. We show that in the latter case we can
dispense with sampling altogether. For each component, suppose we are
given one bit per type of Alice. Whenever an action has
probability at least $3/4$ at that type in the component, the bit must
identify this action. Otherwise either answer is allowed.
Computing even these bits is $\PPAD$-hard (\Cref{thm:partial}).

\paragraph{Two consequences.}
First, we obtain the same completeness result when each player is
recommended a vector of action probabilities in $[0,1]^n$ and may deviate
as a function of the entire vector (\Cref{cor:cube}). Second, consider
a sequence of pairs of such vectors. Polytope swap regret
\citep{mansour} measures the smallest swap regret achievable by decomposing
each vector into a distribution over pure strategies with the given mean.
We show that finding a polynomial-length sequence with inverse-polynomial
average polytope swap regret for both players is $\PPAD$-hard, even if
one can choose the whole sequence offline and need never exhibit the
decompositions (\Cref{thm:learn}).

\subsection{Related Work}

\paragraph{Normal-form correlated equilibrium.}
Several notions of correlated equilibrium arise in Bayesian games,
depending on the information available to the mediator and the players
\citep{fujii}. Our results concern the normal form throughout.
A Bayesian game can be written as an extensive-form game in which
chance draws the types and the second player does not observe the
first player's action. \citet[Theorems 1 and 3]{upper} show that
computing an exact NFCE in perfect-recall extensive-form games is in
$\PPAD$ and prove $\PPAD$-hardness for two specific bounds on the
support size in two-player games.
\citet{eriksson} reports related approximate hardness results under
specific support restrictions. These results leave open the question
above for larger polynomial bounds. Our lower bound applies
to every sufficiently large polynomial output bound, already for a
single simultaneous move with two actions per player.

\paragraph{Correlated equilibrium on polytopes.}
\citet{fixed} study correlated equilibria in games with convex strategy
sets. For multilinear games on explicitly given rational polytopes,
their Theorem~4 proves hardness for every fixed polynomial support bound
at exponentially small error, and at inverse-polynomial error assuming
the PCP-for-$\PPAD$ conjecture specified there. Their two-player hardness
result on the cube allows payoffs quadratic in a player's own strategy.
Our cube games have payoffs affine in each player's strategy separately.
We obtain unconditional hardness at inverse-polynomial error.
Our proof builds on their idea of considering several lengths of a walk
on recommendations \citep[Lemma 3.7]{fixed}. We explain in \Cref{sec:overview} how to use the two
inputs of a single gate to implement this idea with binary actions.
This addresses the question of hardness for Bayesian
and extensive-form games raised in their Section~7.

\paragraph{Support complexity.}
For two-player $m\times m$ matrix games and sufficiently small fixed
$\eps>0$, \citet{support} show that the worst-case minimum number of
pure action profiles supporting an $\eps$-correlated equilibrium is
$\Theta(\log^2 m)$. Substituting $m=2^n$ gives an $O(n^2)$ upper bound
for constant error here. The special structure of the Bayesian game
gives a quadratic upper bound even for zero error. Our question is
computational. How hard is it to find an equilibrium when we allow the
algorithm considerably more support than is needed for existence?
A different measure of sparsity counts the number of product distributions
in a mixture \citep{chen}. A single such component can already put positive
probability on all $4^n$ profiles.

\paragraph{Approximation and learning.}
\citet[Theorem 3.11]{dagan} give a polynomial-time approximation scheme
for NFCE in extensive-form games with a constant number of players.
For Bayesian games, \citet[Theorem 12]{peng} give dynamics whose number
of rounds for a fixed accuracy is independent of the number of types.
See also \citet{chen} for approximate correlated equilibrium on convex
strategy sets, including Bayesian games.
Our lower bound for learning concerns the dependence on $1/\eps$ for
polytope swap regret. Profile swap regret allows a more general
decomposition of the average profile. \citet[Theorems 8, 21 and 29]{profile}
compare these notions and give efficient algorithms for profile swap regret
and the corresponding equilibrium concept.

\paragraph{Organization.}
\Cref{sec:prelim} gives the definitions and upper bounds.
\Cref{sec:overview} sketches the reduction. \Cref{sec:predict,sec:game,sec:binary}
prove the main result. \Cref{sec:partial,sec:learning} give the consequences
for partial descriptions, continuous recommendations and learning.
\Cref{sec:access,sec:time,sec:other} consider other ways of accessing
an equilibrium, running time, and variants of the search problem.

\section{Preliminaries and Notation}\label{sec:prelim}

For a positive integer $n$, let $[n]=\{1,\ldots,n\}$. We use
$\one\{\cdot\}$ for the indicator of an event, $[z]_+=\max\{0,z\}$
and $\clip{z}=\min\{1,[z]_+\}$. All logarithms are to base two.
For a vector $x$, write $\norm{x}_\infty=\max_i\abs{x_i}$,
$\norm{x}_1=\sum_i\abs{x_i}$ and $\norm{x}_2=(\sum_i x_i^2)^{1/2}$.

\subsection{Bayesian Games}

In a finite two-player Bayesian game a prior specifies a joint
distribution of private types. Each player observes only her own type
and chooses an action. Each player's payoff is a function of both types
and actions. A pure strategy specifies one action for each of the player's possible
types. We use an explicit rational prior and payoff tables, with payoffs
in $[0,1]$. Applying correlated equilibrium to the game on pairs of
pure strategies, with payoffs averaged over the prior, gives the NFCE
of this game.

For the reduction we focus on the following symmetric games. Alice and Bob have independent
uniform types in $[n]$. Both have action set $\{0,1\}$. If their types
are $i,j$ and they play $a,b$, respectively, Alice gets $v_{ij}(a,b)$
and Bob gets $v_{ji}(b,a)$. Here $v_{ij}(a,b)$ is a rational number in
$[0,1]$. The input lists these numbers explicitly. We first allow arbitrary
rational payoffs and subsequently reduce to zero-one payoffs.

We write $u(x,y)$ for Alice's expected payoff when the players independently
take action $1$ with probabilities $x_i$ and $y_j$ at types $i$ and $j$,
respectively. Thus, for $x,y\in[0,1]^n$,
\[
 u(x,y)=\frac{1}{n^2}\sum_{i,j\in[n]}
 (1-x_i,\ x_i)
 \begin{pmatrix}
 v_{ij}(0,0)&v_{ij}(0,1)\\
 v_{ij}(1,0)&v_{ij}(1,1)
 \end{pmatrix}
 \binom{1-y_j}{y_j}.
\]
Bob's expected payoff is $u(y,x)$. This notation includes pure strategies
$x,y\in\{0,1\}^n$. We refer to an arbitrary vector in $[0,1]^n$ as a
\emph{behavioral strategy}. Any distribution over pure strategies with
mean $x$ gives payoff $u(x,y)$ against an independent opponent of mean $y$.
This follows from affinity in each argument.

\begin{definition}[Normal-form correlated equilibrium]\label{def:nfce}
Let $(A,B)$ be a random pair of pure strategies drawn independently of
the types. Alice sees $A$ and Bob sees $B$. Define Alice's \emph{swap regret} by
\[
 \Reg_A&=\max_{\phi:\{0,1\}^n\to\{0,1\}^n}
       \E\big[u(\phi(A),B)-u(A,B)\big]\\*
 &=\E_A\left[\max_{a'\in\{0,1\}^n}
       \E\big[u(a',B)-u(A,B)\mid A\big]\right].
 \numberthis{eq:regret}
\]
Define $\Reg_B$ by interchanging $A$ and $B$.
The law of $(A,B)$ is an $\eps$-approximate NFCE if
$\max\{\Reg_A,\Reg_B\}\le\eps$. We call a $0$-approximate NFCE an NFCE.
\end{definition}

The equality in \eqref{eq:regret} holds because the function $\phi$ can
choose its value separately at each recommendation. Consequently, even
if the best change at type $i$ depends on all other recommended bits,
it is an admissible deviation. The expectation outside the maximum is
also important. We bound the total expected gain, allowing a larger
conditional gain at an unlikely recommendation.

\paragraph{Why the recommendation matters.}
Take two types and let both players receive one if their actions match
and zero otherwise. Let $V,W$ be independent fair bits. Consider
\[
 A=(V,W),\qquad B=(V\oplus W,V\oplus W),
\]
where $\oplus$ denotes addition modulo two. At every pair of types the
two realized actions are independent fair bits. Nevertheless, Alice can
infer Bob's action from $A$. By playing $V\oplus W$ at both types, she
raises her payoff from $1/2$ to $1$. Now replace $V\oplus W$ in Bob's
recommendation by a fresh independent fair bit, again repeated at both
types. This is an exact NFCE. Both players have the same marginal laws
of recommendations as before, and even the joint law of types and played
actions is unchanged. See also \citet[Appendix G.2]{fujii}.

\subsection{Existence, Membership and Approximation}

Let $\Delta_i(y)$ denote the expected payoff difference between actions
$1$ and $0$ conditional on having type $i$, against $y$. This is the
affine function
\[
 \Delta_i(y)=\frac1n\sum_{j=1}^n
 \big((1-y_j)(v_{ij}(1,0)-v_{ij}(0,0))
       +y_j(v_{ij}(1,1)-v_{ij}(0,1))\big).
\]
For independent play Alice's best-response gain is
\[
 \Gap(x,y)=\max_{x'\in[0,1]^n} u(x',y)-u(x,y)
 =\frac1n\sum_{i=1}^n\big([\Delta_i(y)]_+-x_i\Delta_i(y)\big).
 \numberthis{eq:gap}
\]
A pair $(x,y)$ is an $\eps$-Bayesian Nash equilibrium if both
$\Gap(x,y)$ and $\Gap(y,x)$ are at most $\eps$. For independent
recommendations of means $x,y$, these are exactly the two regrets in
\Cref{def:nfce}. Indeed, the opponent's distribution is unchanged upon
conditioning on one's own recommendation.

We work with total search problems. A polynomial-time many-one reduction
maps an instance to one instance of the target problem and recovers a
valid solution from \emph{any} valid answer in polynomial time.
Recall that $\PPAD$ is the class of total search problems reducible to
the directed parity problem \textsc{End-of-Line} \citep{pap}.
In this problem predecessor and successor circuits specify a graph on
bit strings, with in-degree and out-degree at most one. Given a source,
one seeks another vertex with unequal in-degree and out-degree. As usual,
an edge is present when the two circuits agree on it.

\begin{proposition}\label{prop:member}
In the symmetric games above, an exact NFCE can be found in $\PPAD$.
There is a polynomial $b_0$ such that the output uses at most $b_0(N)$
bits, is invariant under exchanging the players, and has support size
at most $(n+1)^2$.
\end{proposition}
\begin{proof}
Consider the self-map of $[0,1]^n$ given by
\[
 x_i\longmapsto\clip{x_i+\Delta_i(x)}\qquad (i\in[n]).
\]
At a fixed point, $\Delta_i(x)>0$ implies $x_i=1$ and $\Delta_i(x)<0$
implies $x_i=0$. Hence $(x,x)$ is a Bayesian Nash equilibrium.
The map uses only rational affine operations, minimum and maximum, and
has a polynomial-size circuit. By the characterization
$\mathsf{Linear\text{-}FIXP}=\PPAD$ of
\citet[Theorem 26, full version]{linear}, finding an exact rational
fixed point of polynomial bit length is in $\PPAD$.

Let $D_x$ denote the distribution of $(\one\{r<x_i\})_{i\in[n]}$
for a uniform $r\in[0,1]$. Sort the coordinates of $x$ together with
$0$ and $1$. Each interval between consecutive distinct values
contributes one strategy of probability equal to the length of that
interval. Thus $D_x$ has mean $x$ and at most $n+1$ atoms.
The product $D_x\otimes D_x$ has all the desired properties.
\end{proof}

\paragraph{General two-player games.}
For arbitrary finite action and type sets and a possibly correlated
prior, chance can draw the pair of types, after which Alice and Bob
move in order. Each player sees only their own type. In particular
Bob does not see Alice's action. The resulting tree has polynomial
size and perfect recall, since each player moves just once. A pure
plan in the tree specifies one action per type. This identification
preserves payoffs for every plan pair and hence all deviation gains.
The general membership result of \citet[Theorem 1 and Corollary 2]{upper}
therefore gives an exact rational NFCE in $\PPAD$ of polynomial encoding
length. Enlarge $b_0$ to accommodate this upper bound as well.

\paragraph{Verification.}
In \Cref{thm:main}, any fixed polynomial $b\ge b_0$ suffices. A list
specifies pure strategy pairs and positive rational weights summing to one.
To verify it, group records with the same Alice recommendation $a$, form
$y=\E[B\mid A=a]$ in each group and average $\Gap(a,y)$ with the group
probabilities. Repeat for Bob. In general games,
for each group maximize the payoff contribution of each own type over
its possible actions, weighted by the joint prior and the conditional
distribution of opposing strategies. This also takes polynomial time. If
$\alpha=h/k$ for positive integers $h,k$, the comparison of a nonnegative
rational regret $r$ with $N^{-\alpha}$ amounts to checking $N^h r^k\le1$.

\begin{proposition}[A PTAS for independent uniform types]\label{prop:ptas}
For $0<\eps\le1$, a symmetric $\eps$-Bayesian Nash equilibrium and an
explicit $\eps$-approximate NFCE can be computed in time $N^{O(1/\eps^2)}$
for the games of \Cref{prop:member}.
\end{proposition}
\begin{proof}
Fix a symmetric exact equilibrium $(x^*,x^*)$ and set
$k=\lceil 2/\eps\rceil$. Suppose we sample $k^2$ independent pairs
$(j,b)$, each consisting of a uniform opponent type and an action drawn
according to $x_j^*$. For each $i$, let $s_i$ be the sample average
of $v_{ij}(1,b)-v_{ij}(0,b)$. Its expectation is $\Delta_i(x^*)$
and its variance is at most $1/k^2$. By Cauchy--Schwarz the expected
absolute error is at most $1/k$ for each $i$. Averaging over $i$ shows
that some sample satisfies
\[
 \frac1n\sum_i\abs{\Delta_i(x^*)-s_i}\le1/k.
\]
We do not know $x^*$. Instead, enumerate the $(2n)^{k^2}$ possible
samples. For each one, look for an $x\in[0,1]^n$ satisfying
\[
 \frac1n\sum_i\abs{\Delta_i(x)-s_i}\le1/k,
 \qquad
 \frac1n\sum_i([s_i]_+-x_i s_i)\le1/k.
\]
These are linear constraints after introducing an upper bound variable
for each absolute value, so feasibility can be decided in polynomial
time \citep{lp}. For $z\in[0,1]$, the function $s\mapsto[s]_+-zs$
is $1$-Lipschitz. Hence $x^*$ satisfies both constraints for the sample
above by \eqref{eq:gap}. Conversely, for \emph{any} feasible solution,
the same Lipschitz bound gives $\Gap(x,x)\le2/k\le\eps$.
Return $(x,x)$ and $D_x\otimes D_x$.
\end{proof}

\subsection{The Search Problem Used in the Reduction}\label{sec:pure}

We reduce from $\PC$ with two kinds of gates, which is $\PPAD$-complete
by \citet[Theorem 2.1]{pc}. An instance has $d$ wires, indexed by $[d]$. Every wire is the
output of exactly one gate and may be used as an input to several gates.
The three wires incident to each gate are pairwise distinct.
Cycles are allowed. The goal is to label each wire by $0,1$ or $\bot$,
where $\bot$ stands for an undetermined value, subject to the following
rules.
\begin{itemize}
\item A $\mathrm{NOR}$ gate has two inputs and one output. If both inputs
are $0$, the output must be $1$. If at least one input is $1$, the output
must be $0$. Otherwise the output is unrestricted.
\item A $\mathrm{PURIFY}$ gate has one input and two outputs. If its input
is $0$ or $1$, both outputs must equal the input. In all cases at least
one output must belong to $\{0,1\}$.
\end{itemize}

Associate a map $f:[0,1]^d\to[0,1]^d$ with the circuit. On inputs $x,y$
the gates write the following values to their output wires.
\[
 \mathrm{NOR}(x,y)&=\clip{3-4(x+y)},\\*
 \mathrm{PURIFY}(x)&=\big(\clip{4x-1},\clip{4x-2}\big).
 \numberthis{eq:map}
\]
In particular, each coordinate $f_i$ depends on at most two input wires.

\begin{lemma}\label{lem:pure}
If $\norm{x-f(x)}_\infty\le1/8$, a solution to $\PC$ is obtained by
reading every $x_i\le1/4$ as $0$, every $x_i\ge3/4$ as $1$, and every
other coordinate as $\bot$.
\end{lemma}
\begin{proof}
For $\mathrm{NOR}$ the prescribed value is exactly one when both inputs
are at most $1/4$, and exactly zero when either input is at least $3/4$.
For $\mathrm{PURIFY}$, both prescribed values are zero at inputs at most
$1/4$ and one at inputs at least $3/4$. At an arbitrary input, the second
value is zero if the input is at most $1/2$, and the first value is one
if the input is at least $1/2$. An error of $1/8$ preserves every forced
binary value under the stated reading.
\end{proof}

\section{Proof Sketch and Technical Overview}\label{sec:overview}

We first state the guarantee that we prove for the reduction.
For a finite random variable $A$ with probabilities $\pi(a)$, its
entropy in bits is $\Ent(A)=\sum_{a:\pi(a)>0}\pi(a)\log(1/\pi(a))$.
The conditional entropy $\Ent(A\mid B)$ is the average entropy of the
conditional distributions of $A$ given $B$. The mutual information
$I(A;B)=\Ent(A)-\Ent(A\mid B)$ measures how much observing $B$ reduces
this entropy. We use the same definitions conditional on another random
variable, averaging over its values. We use two standard properties
\citep{cover}. The chain rule gives
$I(A;B,C)=I(A;B)+I(A;C\mid B)$. If $A$ and $C$ are independent given
$B$, the data processing inequality gives $I(A;C)\le I(A;B)$.
Indeed, the second term in the chain rule is then zero, and expanding
in the other order gives $I(A;C)+I(A;B\mid C)\ge I(A;C)$.

\newcommand{\decodestatement}{%
Fix an integer $c\ge1$ and a rational $\alpha>0$. There is a polynomial-time
reduction mapping a $\PC$ instance to a symmetric zero-one game as in \Cref{thm:main}, and
a deterministic polynomial-time algorithm which, given the instance and
one pure strategy $A$ of Alice, outputs a valid solution or reports
failure. For every $N^{-\alpha}$-approximate NFCE satisfying
$I(A;B)\le c\log N$, the probability of success over $A$ is greater
than $3/4$.}
\begin{theorem}\label{thm:decode}
\decodestatement
\end{theorem}

There is no restriction on the number of strategies or the precision
of the probabilities in \Cref{thm:decode}. To deduce hardness for a
list of at most $N^c$ profiles, simply run the algorithm on all of Alice's
strategies in the list. At least one must succeed since $I(A;B)\le
\Ent(A)\le c\log N$.

\paragraph{Why is correlation a problem?}
Our goal is to read from a recommendation a point $x$ for which
$f(x)$ is close to $x$. Suppose for the moment that we could store
a number in $[0,1]$ instead of a bit at each type. If Alice and Bob
used independent strategies, we could ask Bob to copy Alice's vector
in expectation and ask Alice to apply $f$ to Bob's vector. This would
give the desired fixed-point condition. With correlation, the vector
Bob sees in expectation depends on \emph{his} recommendation. Alice
then averages over the possible recommendations of Bob given her own.
In general, averaging the values of $f$ at several points can give a
very different answer from evaluating $f$ at their average.

\paragraph{A walk on recommendations.}
Starting from Alice's recommendation $A$, draw Bob's recommendation
$B$ conditionally on $A$, then draw a fresh recommendation $A'$ of
Alice conditionally on $B$. This is one step of a walk on Alice's
recommendations. To implement a conditional mean, we give a player
several types, one for each threshold on a fine grid. The best response
at each type indicates whether the mean exceeds its threshold. The
fraction of positive answers approximates the mean. Thus we can use a longer
walk in place of a single step.

Let $D$ and $D'$ be the endpoints of two independent walks of length
$t$ starting at the same $A$. If the two endpoints are informative
about very different aspects of $A$, predicting Alice's vector from
one endpoint may be difficult. We first choose a length $t$ for which
\[
                         I(D;A\mid D')\le K
\]
for a constant $K$. Following the multiscale approach of \citet{fixed},
we consider geometrically increasing walk lengths. Reversibility makes
the sum of these quantities telescope. Thus logarithmically many
lengths suffice for a constant information bound at one of them, and
even the largest length is polynomial. The game includes all the
lengths, and the algorithm tries all of them.

\paragraph{What should we try to predict?}
Even one bit of uncertainty can make a coordinate of $x$ very different
from its conditional mean. Moreover, the coordinate with the largest
error can depend on the entire vector. Our main observation is that
we only need to predict the inputs to \emph{one} gate. Given a proposal
$x$, record the index $k$ of a wire attaining $\norm{x-f(x)}_\infty$,
together with the values of the at most two inputs determining $f_k(x)$.
We round all proposals to a fixed grid. Thus this record has only $O(d)$
possible values.

We make a constant number of successive proposals. Each new proposal
can depend on the preceding records. Write $L$ for the string of preceding records, $X$ for the current
proposal, and $U$ for the random shift used to round the proposals.
Both $L$ and $X$ are determined by $(A,U)$. Our construction enforces the following relation,
where the approximation is in expected maximum coordinate error.
\[
 H(a,p)=\E[X\mid D=a,L=p],\qquad V=f(H(D,L)),\qquad
                 X\ \simeq\ \E[V\mid A,U].
\]
Only the endpoint $D$ enters this equation. The second endpoint $D'$
is used for the analysis.

By the chain rule, at some stage the next record reveals very little
about $D$ given $D'$ and the preceding records. Hence learning the
record hardly changes the prediction of $V$, a function of $D$ and
$L$. Why does this help us predict $X$, which depends on the start
of the walk? Given $A,U$, the extra observation $D'$ is independent
of $V$. Consequently, in both predictions of $V$, before and after
revealing the record, we can first average $V$ given $A,U$. By the
display above this is close to $X$. Thus revealing the record hardly
changes the prediction of $X$ either. But after learning the record
we know the two inputs \emph{exactly}. Hence their predictions were
already accurate on average. Since $D$ and $D'$ have the same law
given $A,U$, this also holds for the two inputs predicted from $D$
and $L$. Each input changes the gate value by at most four times the
change in that input. This bounds the error at the chosen wire and
hence the maximum error over all wires. \Cref{sec:predict}
makes this argument precise.

\paragraph{How do we implement the conditioning?}
For each possible string $p$ place a separate proposal in the game. To
compute a conditional mean given an endpoint, average both the indicator
that the preceding records equal $p$ and the proposal multiplied by this
indicator. The ratio of the two averages is the desired conditional mean.
The two difficulties are that neither player directly sees the other's
bits and that the denominator may be very small.

For the first difficulty, averaging over a long walk has a second use.
The resulting numbers change little when we replace $A$ by $A'$.
By shifting the thresholds used for rounding, we arrange that even the
\emph{bits} representing these numbers agree with high probability.
Consequently, Bob can evaluate Boolean clauses on Alice's bits, and
Alice can take their conjunction. These two steps suffice to check an
entire string of records. For the second difficulty, observe that each
gate in \eqref{eq:map} is an affine function followed by clipping.
We can multiply a threshold comparison by the denominator. The resulting
comparison is linear, and its error is already weighted by the probability
of visiting $p$. We never need a lower bound on this probability.

\paragraph{From comparisons to binary games.}
We give one type to each comparison. A single payoff difference implements
an affine test of the conditional probabilities of the other player's
actions. A final construction replaces rational payoffs by bits using
additional independent type labels. We give this step separately in
\Cref{sec:binary}, since it applies to arbitrary recommendation laws.

\section{Predicting the Inputs of One Gate}\label{sec:predict}

This section does not use payoffs. We first choose a walk length and
then give a sufficient condition on a sequence of proposals for one of
them to solve the circuit.

\subsection{Choosing the Walk Length}

Write $\pi$ for the law of $A$. On the support of $\pi$ let
\[
 P(a,a')=\sum_b \Prb(B=b\mid A=a)\Prb(A=a'\mid B=b).
\]
We omit terms of zero marginal probability. The walk is reversible, i.e.,
$\pi(a)P(a,a')=\pi(a')P(a',a)$, since both sides are
\[
  \sum_b\Prb(B=b)\Prb(A=a\mid B=b)\Prb(A=a'\mid B=b).
\]
In particular, $\pi$ is stationary. Reversibility holds also for $P^t$
by reversing each path. Given $A$, draw $D,D'$ independently with law
$P^t(A,\cdot)$. Both have marginal law $\pi$. The following diagram
shows the two experiments we use. A single arrow on the left is a
conditional draw. Each arrow on the right comprises $t$ full steps.
\[
   A\ \longrightarrow\ B\ \longrightarrow\ A'
   \qquad\qquad\qquad
   D'\ \xleftarrow{\ P^t\ }\ A\ \xrightarrow{\ P^t\ }\ D .
\]

\begin{lemma}\label{lem:time}
For positive integers $S$ and $t_0$, the sum of $I(D;A\mid D')$
over $t=t_0,2t_0,\ldots,2^{S-1}t_0$ is at most $I(A;B)$.
\end{lemma}
\begin{proof}
Let $h(t)$ denote the entropy of the endpoint of a stationary $t$-step
walk conditional on its start. Given $D'$, the path through $A$ to $D$
is a $2t$-step walk by reversibility. Given $A$, its two endpoints are
independent. Therefore
\[
 I(D;A\mid D')=\Ent(D\mid D')-\Ent(D\mid A,D')=h(2t)-h(t).
\]
Summing gives $h(2^S t_0)-h(t_0)\le\Ent(A)-h(t_0)$. This last difference
is the mutual information between the start and the endpoint at time
$t_0$. The first conditional draw on the way to the endpoint is $B$,
so data processing bounds the difference by $I(A;B)$.
\end{proof}

\subsection{Successive Proposals}

Fix a time $t$ and let $U$ be uniform on a finite set, independently of
all the recommendations and walks. Later $U$ will select the shift used
for rounding. For a positive integer $K$ set
\[
 g=2048,\qquad \tau=1/g,\qquad T=Kg^2 .
\]
We only use that $42\tau<1/32$ and $K/T=\tau^2$.

For $j\in[T]$ let $X^{(j)}=X^{(j)}(A,U)$ be a vector in
$\{0,\tau,2\tau,\ldots,1\}^d$. Given $X^{(j)}$, let $k$ be the smallest
index maximizing $\abs{(X^{(j)})_k-f_k(X^{(j)})}$. The \emph{record} $Z_j$
consists of $k$ and the values in $X^{(j)}$ of the two inputs to the gate
writing $k$, in circuit order. For a single input we record it twice.
Let $L_j=(Z_1,\ldots,Z_{j-1})$, so $L_1$ is empty. For every possible
prefix $p$ of length $j-1$ put
\[
 H_j(a,p)&=\E[X^{(j)}\mid D=a,L_j=p],\\*
 m_j&=\E\big[f(H_j(D,L_j))\mid A,U\big].
 \numberthis{eq:predict}
\]
On a conditioning event of probability zero we assign value zero.
The order of operations in \eqref{eq:predict} is important. We first
average the proposal given the endpoint and the prefix, then apply $f$,
and finally average over the endpoint given the start and the shift.

\begin{lemma}\label{lem:prediction}
Suppose $I(D;A\mid D')\le K$ and for every $j\in[T]$,
\[
               \E\norm{X^{(j)}-m_j}_\infty\le 2\tau .
               \numberthis{eq:target}
\]
Then for some $j\in[T]$,
$\E\norm{X^{(j)}-f(X^{(j)})}_\infty\le42\tau$.
\end{lemma}
\begin{proof}
Since all records are determined by $(A,U)$ and $U$ is independent,
the chain rule gives
\[
 \sum_{j=1}^T I(D;Z_j\mid D',L_j)
  = I(D;Z_1,\ldots,Z_T\mid D')
  \le I(D;A,U\mid D')\le K .
\]
Fix a stage with summand at most $\tau^2$ and suppress the stage
index $j$. For the rest of the proof subscripts on $X,H,m$ denote
coordinates. We prove that revealing $Z$ changes the conditional mean of $X$
very little. More precisely,
\[
 \E\norm{\E[X\mid D',L,Z]-H(D',L)}_\infty\le5\tau .
 \numberthis{eq:smallchange}
\]

To see this, first consider $V=f(H(D,L))$. Once $L$ is given, $V$ is
a function of $D$ with each coordinate in $[0,1]$. Thus the maximum
change of its coordinate means is bounded by the total variation
distance between the two laws of $D$. Here $\dist$ denotes law and
$\TV(\mu,\nu)=\frac12\sum_a\abs{\mu(a)-\nu(a)}$. Pinsker's inequality
and Jensen's inequality give \citep{cover}
\[
 &\E\norm{\E[V\mid D',L,Z]-\E[V\mid D',L]}_\infty\\*
 &\qquad\le\E\,\TV\big(\dist(D\mid D',L,Z),\dist(D\mid D',L)\big)\\*
 &\qquad\le\sqrt{\frac{\ln 2}{2}I(D;Z\mid D',L)}\le\tau .
\]
Here the relative entropy in bits of $\mu$ with respect to $\nu$ is
$\sum_{a:\mu(a)>0}\mu(a)\log(\mu(a)/\nu(a))$ when $\nu$ is positive
on the support of $\mu$. Averaging this quantity for the displayed
conditional laws gives $I(D;Z\mid D',L)$.

Given $A,U$, the additional endpoint $D'$ tells us nothing about $D$.
It follows that $\E[V\mid A,U,D']=m$. Both $L$ and $Z$ are functions
of $A,U$, so the tower property lets us replace $V$ by $m$ in both
conditional expectations above. Replacing $m$ in turn by $X$ costs
at most $2\tau$ in each term by \eqref{eq:target} and Jensen's inequality.
Finally, $\E[X\mid D',L]=H(D',L)$ since $D$ and $D'$ have the same
conditional law given $A,U$. This proves \eqref{eq:smallchange}.

Let $i$ be either of the two input indices specified by the record.
The index $i$ is random, but both $i$ and $X_i$ are determined by $Z$.
The $i$-th coordinate of $\E[X\mid D',L,Z]$ is therefore exactly $X_i$.
Taking that coordinate in \eqref{eq:smallchange} and using symmetry
again gives
\[
               \E\abs{X_i-H_i(D,L)}\le5\tau .
\]
The maximizing index $k$ is known given $A,U$, so $m_k$ is the
conditional mean of $f_k(H(D,L))$ given $A,U$. Each of the two inputs
has coefficient of magnitude at most four in \eqref{eq:map}. Hence
\[
 \E\norm{X-f(X)}_\infty
 &=\E\abs{X_k-f_k(X)}\\*
 &\le\E\norm{X-m}_\infty+\E\abs{f_k(H(D,L))-f_k(X)}\\*
 &\le2\tau+4(5\tau+5\tau)=42\tau .\qedhere
\]
\end{proof}

The reason for including the input values in the record is now apparent.
A bound on each fixed coordinate separately would not have sufficed,
since the worst gate is chosen after seeing the whole proposal.
Moreover, at the stage supplied by the lemma, Markov's inequality gives
\[
 \Prb\big(\norm{X^{(j)}-f(X^{(j)})}_\infty>1/8\big)\le8\cdot42\tau<1/4.
\]
Trying all proposals and checking the error therefore suffices. We need
not know which stage satisfies the conclusion.

\section{Implementing the Proposals in a Bayesian Game}\label{sec:game}

Our goal in this section is to enforce \eqref{eq:target} by the incentives
of a two-player Bayesian game. We begin with two simple operations that
we will use repeatedly.

\subsection{Comparisons and Conditional Expectations}

We specify the game by a list of affine comparisons. For example, to
ask Alice whether the conditional probability that Bob plays $1$ at
type $\ell$ is at least $1/3$, we give Alice a type at which the
payoff difference between her two actions is proportional to
$\E[B_\ell\mid A]-1/3$.

In general, a type $i$ asks whether
\[
                a_i+\sum_{\ell=1}^n b_{i\ell}z_\ell\ge0,
                \numberthis{eq:test}
\]
where $z_\ell$ is the conditional probability of an opposing $1$ at
type $\ell$ given the player's full recommendation. To specify which
player performs each comparison, we label it Alice or Bob. Both players
have the same type set, namely the disjoint union of the two lists,
of total size $n$. We use Alice's answers on the first list and Bob's
answers on the second. All bits, including the unused ones, remain in
the recommendations on which we condition.

For own type $i$, opposing type $\ell$, and actions $x,y\in\{0,1\}$,
give both players, in their own order, the payoff
\[
              v_{i\ell}(x,y)=\frac12+
                 \frac{x}{64n}\left(\frac{a_i}{n}+b_{i\ell}y\right).
              \numberthis{eq:payoff}
\]
All our comparisons have $\abs{a_i},\abs{b_{i\ell}}\le16n$, so these
are valid payoffs in $[0,1]$. The players have independent uniform types.
For Alice, conditional on $A$ and type $i$, averaging over Bob's type
gives the difference between playing $1$ and playing $0$ as
\[
       \frac{1}{64n^2}
       \left(a_i+\sum_{\ell=1}^n b_{i\ell}\E[B_\ell\mid A]\right).
\]
The analogous formula holds for Bob.

Fix a tolerance $\xi>0$ with $1/\xi$ integral. Call a recommendation
\emph{good} if every comparison with absolute left-hand side greater
than $\xi$ is answered correctly. Either bit is allowed within this
tolerance. A recommendation that is not good admits a change of one
bit with conditional gain greater than $\xi/(64n^3)$, since the type
in question occurs with probability $1/n$. By \eqref{eq:regret}, if
both regrets are at most
\[
                      \eps_0=\frac{\xi^2}{64n^3},
                      \numberthis{eq:eps0}
\]
then each player receives a bad recommendation with probability at
most $\xi$. This conclusion holds simultaneously for all comparisons
on a good recommendation, irrespective of how many there are.

\paragraph{Representing numbers by bits.}
We represent a number by the fraction of ones in a block of bits.
The following observation lets us use the same rounding argument
throughout the construction.

\begin{lemma}\label{lem:round}
Let $\theta_r=(r+\lambda)/h$ for $0\le r<h$, where $h$ is a positive
integer and $0<\lambda\le1$. Fix $s\in\R$ and $w,\delta\ge0$.
Suppose the answer to $w(s-\theta_r)\ge0$ is correct whenever
$\abs{w(s-\theta_r)}>\delta$. If $z$ is the fraction of answers equal
to one, then
\[
                     w\abs{z-\clip{s}}\le w/h+\delta .
\]
\end{lemma}
\begin{proof}
Assume $w>0$, as otherwise the assertion is immediate. All thresholds
strictly below $s-\delta/w$ are accepted and all strictly above
$s+\delta/w$ are rejected. The fraction of thresholds below any $v$
is within $1/h$ of $\clip{v}$, whether ties are included or excluded.
The claim follows since clipping is $1$-Lipschitz.
\end{proof}

\paragraph{Averaging along the walk.}
Suppose Alice has a block of bits of average $Y(A)$. To pass its
conditional mean to Bob, ask him to compare $\E[Y(A)\mid B]$ with
$r\xi$ for $r=1,\ldots,1/\xi$. These are affine tests since $Y$ is an
average of bits. On a good recommendation the average of his answers
differs from $\E[Y(A)\mid B]$ by at most $2\xi$ by \Cref{lem:round}.
For any number of blocks processed in parallel, the expected maximum
error is at most $2\xi+\xi=3\xi$, allowing for bad recommendations.

Passing the result back to Alice implements one step of $P$ up to
rounding. In fact, the exact two conditional means give
\[
       \E\big[\E[Y(A)\mid B]\mid A\big]
       =\sum_{a'}P(A,a')Y(a')=(PY)(A).
\]
For a fixed time $t$ write $Q=P^t$ and let it act coordinatewise
on vectors of functions. Each new conditional expectation can only
decrease the expected maximum of the absolute errors, by Jensen's
inequality. Consequently $2t$ alternating steps starting on Alice's
side implement $Q$ with expected maximum error at most $6t\xi$.
We will use $2t-1$ rounded steps followed by one exact incoming
conditional mean, which Alice uses directly in her comparisons.
The same error bound applies.

\subsection{The Construction}\label{sec:implementation}

We keep $K$ as a free positive integer for now.
Each record in \Cref{sec:predict} has at most $R=d(g+1)^2$ possible
values. We give a separate proposal to every string $p$ of fewer than
$T$ records, including the empty string. Set
\[
 S=T\lceil\log R\rceil,\qquad M=2^S .
\]
Thus there are $\sum_{j=0}^{T-1}R^j<M$ such strings.
In \Cref{sec:size} we choose $K$ large enough that $c\log N\le KS$.
We use $S$ walk
lengths, $J$ choices of the shift, and comparison tolerance $\xi$ given by
\[
 t=M^{24}2^s\quad(0\le s<S),\qquad J=M^{12},\qquad \xi=M^{-40}.
 \numberthis{eq:parameters}
\]
The particular powers only ensure that the error from averaging for a
long time and the rounding error are both small. We will use
$t^{-1/2}\le M^{-12}$ and $t\xi\le M^{-15}$.
The game contains a separate copy of the following comparisons for
each $t$. The walk $P$ is common to all copies, since it conditions
on the same full recommendations.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={draw=heavymaroon,rounded corners=2pt,align=center,
 text width=3.7cm,minimum height=1.15cm,inner sep=4pt}]
\node[box] (f) at (0,0) {Gate values\\$F_p$};
\node[box] (x) at (5.4,0) {Proposals\\$X_p$ for every shift};
\node[box] (v) at (10.8,0) {Visit indicators and\\masked proposals};
\draw[->] (f) -- node[above] {$Q$} (x);
\draw[->] (x) -- node[above] {logic} (v);
\draw[->] (v.south) -- ++(0,-0.75) -| (f.south);
\node[fill=white,inner sep=3pt] at (5.4,-1.35)
 {average over shifts, apply $Q$, evaluate the gate};
\end{tikzpicture}
\caption{The comparisons for one walk length. Each box represents blocks
of bits in Alice's recommendation. Bob's bits implement intermediate
steps of the two applications of $Q$ and the first layer of Boolean tests. The arrows indicate
which bits occur in a payoff comparison.}
\label{fig:cycle}
\end{figure}

The comparisons form a cycle, as illustrated in \Cref{fig:cycle}.
This is a specification of payoffs in a simultaneous game. In particular,
the players need not compute a walk or follow a sequence of instructions.
We start by naming the blocks at the end of the cycle. For each prefix
$p$ and wire $i$, let $F_{pi}$ be the average of $1/\xi$ bits on
Alice's side. Part 3 specifies their comparisons.
For a prefix $p$ at stage $j$, the intended value of $F_p$ at endpoint
$D$ is $f(H_j(D,p))$, with errors weighted by the probability of visiting
$p$ given $D$. Thus $QF_p$ at the start should supply $m_j$ when
$L_j=p$.

\paragraph{1. Form the proposals.}
Pass all the vectors $F_p$ through $2t$ alternating steps as described
above. Write $W_p=QF_p$ for the
ideal result. At the last step, let $\widehat W_{pi}$ be the incoming conditional mean
for coordinate $i$ at prefix $p$. For each $u=0,\ldots,J-1$ give Alice
the $g$ comparisons
\[
            \widehat W_{pi}\ge \frac{r+(u+1/2)/J}{g},
                         \qquad r=0,\ldots,g-1 .
            \numberthis{eq:shift}
\]
Let $X_{pi}(A,u)$ be the fraction of ones in this block. Write $C(A,u)$
for the string of \emph{all} these comparison bits at shift $u$, over
all $p,i,r$ at the fixed time $t$. In particular, $C(A,u)$ determines
every $X_p(A,u)$.

Starting with the empty string, take its proposal, compute its record
as in \Cref{sec:predict}, and append this record to obtain the next
prefix. Continue for $T$ stages. More formally, if $U$ is a uniform
independent shift, the proposal at stage $j$ is
\[
                         X^{(j)}=X_{L_j}(A,U).
\]
Thus $X^{(j)}$ is the proposal actually visited at stage $j$, whereas
$X_p$ is assigned to a fixed string $p$ whether or not it is visited.
The shift is used only in the analysis. All shifts appear in the game.

\paragraph{2. Determine which proposals are visited.}
For each $u$ and $p$, we want the indicator that the above procedure
visits $p$, and the product of this indicator with each bit of the
proposal at $p$. We call the latter bits the masked proposal. We first
describe the Boolean formulas on a fixed input string $C(A,u)$.

For a string $p=(z_1,\ldots,z_{j-1})$ to be visited, each earlier
proposal at $(z_1,\ldots,z_{\ell-1})$ must have record $z_\ell$.
The index and the input values claimed by $z_\ell$ are fixed. Check
the two claimed values and compare the error of the claimed wire
with that of every other wire. Use strict inequality against smaller
indices and weak inequality against larger ones. Each comparison uses
at most six coordinates, three per wire, hence at most $6g$ bits.
For every failing pattern of those bits, include the clause that
forbids it. Namely, take the OR of the literals that disagree with
the pattern. A literal is a bit or its complement. The conjunction
of all the clauses over all earlier positions gives precisely the
desired indicator. For a masked bit, add that bit as a unit clause.
The empty conjunction is one.

Bob implements the ORs and Alice implements the final ANDs. For $h$
literals these comparisons test whether the sum of their conditional
means is at least $1/2$ for OR, or $h-1/2$ for AND. We use a constant
test for an empty conjunction. A clause gets its own type whenever
needed. These tests have at most $M^2$ inputs each, since
$T(d+2)2^{6g}+1\le M^2$ by our choice of $T$ and $M$.
We prove below that replacing the literal values by conditional means
causes little error.

\paragraph{3. Evaluate the gates.}
For each $p$, average Alice's resulting indicators over $u$. For each
coordinate, average the masked bits over $u$ and $r$. Pass the resulting
scalar and vector through $2t$ alternating steps. Write $\widehat w_p$
and $\widehat y_p$ for the last incoming means at Alice.
Ideally, at an endpoint $D$ these equal $\Prb(L_j=p\mid D)$ and
$\Prb(L_j=p\mid D)H_j(D,p)$, respectively. Thus their ratio should
supply the conditional mean in \eqref{eq:predict}.
Write the gate for wire $i$ as $f_i(x)=\clip{\gamma+\beta\cdot x}$, so
$\abs{\gamma}\le3$ and $\norm{\beta}_1\le8$. To define the bits of $F_{pi}$
give Alice the tests
\[
          (\gamma-r\xi)\widehat w_p+\beta\cdot\widehat y_p\ge0,
                    \qquad 1\le r\le1/\xi .
          \numberthis{eq:weighted}
\]
For example, for a $\mathrm{NOR}$ gate with input wires $i_1,i_2$,
the test reads
\[
 (3-r\xi)\widehat w_p-4(\widehat y_{p,i_1}+\widehat y_{p,i_2})\ge0 .
\]
When $\widehat w_p>0$, dividing by $\widehat w_p$ gives precisely the
comparison of the affine part of the gate at $\widehat y_p/\widehat w_p$
with $r\xi$. The test itself is defined even at zero. This completes the construction. All tests
are affine in conditional means of opposing bits. For the Boolean
tests the number of literals is at most the number of available types
when using separate clauses and distinct bits in each clause. The other
tests use averages with bounded coefficients. In particular, all tests
meet the coefficient bounds used in \eqref{eq:payoff}.

\subsection{Why Bob Can Evaluate the Clauses}\label{sec:stable}

Assume from now on that both regrets are at most $\eps_0$. Fix one of
the walk lengths $t$ and put $W_p=QF_p$. We first show that two draws
of Alice's recommendation conditional on the same Bob recommendation
give nearly the same proposals, down to the individual bits.

\begin{lemma}\label{lem:stability}
For a function $Y$ of Alice's recommendation with values in $[0,1]$,
put $W=QY$. If $A'$ is resampled independently of $A$ given $B$, then
\[
                     \E\abs{W(A)-W(A')}^2\le1/t .
\]
\end{lemma}
\begin{proof}
Starting with $Y_0=Y(A)$, alternately take conditional expectations
given $B$ and given $A$, obtaining $Y_1,Y_2,\ldots$ on the same
probability space. Then $Y_{2t}=W(A)$. By the orthogonality of a
conditional expectation and its error,
\[
 \E[(Y_{\ell+1}-Y_\ell)^2]=\E[Y_\ell^2]-\E[Y_{\ell+1}^2].
\]
These errors sum to at most one. They are also nonincreasing.
Indeed, $Y_{\ell-1}$ is a function of the recommendation used to
predict $Y_\ell$, and its mean squared error cannot be smaller than
that of the conditional mean $Y_{\ell+1}$. In particular, the error
at $\ell=2t$ is at most $1/(2t+1)$. Given $B$, the variables $W(A)$
and $W(A')$ are independent with the same law. The expected square
of their difference is twice the expected conditional variance of
$W(A)$ given $B$, hence at most $2/(2t+1)$.
\end{proof}

\begin{lemma}\label{lem:bits}
At each time $t$, the estimates
\[
 \E\max_p\norm{X_p(A,U)-W_p(A)}_\infty&\le\tau+6t\xi+2\xi,
 \numberthis{eq:close}\\*
 \rho:=\Prb(C(A,U)\ne C(A',U))&\le M^{-9}
 \numberthis{eq:stable}
\]
hold for a common independent shift $U$.
\end{lemma}
\begin{proof}
The incoming means $\widehat W$ in Part 1 satisfy
$\E\max_p\norm{\widehat W_p-W_p}_\infty\le6t\xi$.
For a fixed shift, \Cref{lem:round} bounds the rounding error of every
coordinate on a good recommendation by $1/g+\xi$. Allowing an additional
$\xi$ for bad recommendations proves \eqref{eq:close}.

For \eqref{eq:stable}, fix $p,i,r$. On two good recommendations a bit
can differ only when the threshold in \eqref{eq:shift} falls between
$\widehat W_{pi}(A)$ and $\widehat W_{pi}(A')$, with the interval extended by $\xi$ at
both ends. The incoming numbers do not depend on $U$. The $J$ possible
thresholds for this $r$ are spaced $1/(gJ)$ apart, so any interval of
length $h$ contains a random threshold with probability at most
$gh+1/J$. By \Cref{lem:stability} and the bound on the incoming errors,
\[
 \E\abs{\widehat W_{pi}(A)-\widehat W_{pi}(A')}\le t^{-1/2}+12t\xi .
\]
There are fewer than $M^2$ bits in $C(A,U)$ since $gd\le M$. A union
bound, charging the two bad recommendations just once, gives
\[
 \rho\le2\xi+M^2\big(J^{-1}+g(t^{-1/2}+12t\xi+2\xi)\big)\le M^{-9},
\]
where the last step uses \eqref{eq:parameters}.
\end{proof}

\begin{lemma}\label{lem:logic}
At shift $U$, the probability that \emph{any} visit indicator or masked
bit in Part 2 differs from the Boolean formula evaluated on $C(A,U)$
is at most $M^{-4}$.
\end{lemma}
\begin{proof}
Suppose a random bit string differs from a fixed one with probability
at most $\delta$. For a sum of $h$ literals, the difference between
its expected value and its value on the fixed string is at most
$h\delta$. Thus if $\delta\le1/(4M^2)$, every test with at most $M^2$
literals keeps the correct sign with margin at least $1/4$.
This uses the half-integer thresholds in Part 2.

Fix $A,B,U$ and compare $C(A,U)$ with $C(A',U)$ for a fresh draw
given $B$. The conditional means of the latter bits are precisely the
inputs to Bob's tests at this shift. By \eqref{eq:stable} the average
conditional probability of disagreement is $\rho$. Markov's inequality
and the probability of a bad Bob recommendation bound the probability
of any incorrect clause by $\xi+4M^2\rho$.

Now fix $A,U$ and compare Bob's random clause answers with the correct
clause vector on $C(A,U)$. The same argument for Alice's ANDs bounds
the probability of any error by
\[
                  \xi+4M^2(\xi+4M^2\rho)\le M^{-4}.\qedhere
\]
\end{proof}

\subsection{Why the Gate Comparisons Give the Desired Conditional Means}

\begin{lemma}\label{lem:implement}
The proposals of Part 1 satisfy \eqref{eq:target} for every stage and
every walk length in the game.
\end{lemma}
\begin{proof}
Fix a stage $j$ and a prefix $p$ of length $j-1$. At an endpoint $a$
of the walk let
\[
 w_p(a)&=\Prb(L_j=p\mid D=a),\\*
 y_p(a)&=\E[\one\{L_j=p\}X^{(j)}\mid D=a]=w_p(a)H_j(a,p).
\]
These are exactly the incoming values in Part 3 if the logic and
averaging are exact. Indeed, by reversibility the conditional law
of the start $A$ given $D=a$ is $Q(a,\cdot)$. For example,
\[
 w_p(a)=\sum_{a'}Q(a,a')\Prb_U(L_j(a',U)=p).
\]
Here $L_j(a',u)$ denotes the prefix obtained at recommendation $a'$
and shift $u$. The same identity holds with the indicator multiplied
by the proposal. The average over shifts in Part 3 is essential, since
$H_j$ in \eqref{eq:predict} conditions on the prefix and endpoint alone.

Let $e(a)$ be the maximum absolute difference between the incoming
values $\widehat w_p(a),\widehat y_p(a)$ and the corresponding ideal
values, over the prefixes at this stage and all coordinates.
By \Cref{lem:logic}, the expected maximum error of the averages
\emph{before} the walk is at most $M^{-4}$. Indeed, at fixed $A$ this
maximum is bounded by the fraction of shifts with any error. Applying
the walk estimate and using stationarity gives
\[
                          \E e(D)\le M^{-4}+6t\xi .
\]

Consider a good recommendation $a$. Replacing
the incoming values in \eqref{eq:weighted} by their ideal values changes
the left-hand side by at most $12e$, since $\abs{\gamma-r\xi}\le4$ and
$\norm{\beta}_1\le8$. The ideal left-hand side is
$w_p(a)(\gamma+\beta\cdot H_j(a,p)-r\xi)$. Applying \Cref{lem:round} with $w=w_p$ and
$\delta=12e+\xi$ gives
\[
             w_p(a)\norm{F_p(a)-f(H_j(a,p))}_\infty
                     \le w_p(a)\xi+12e(a)+\xi .
\]
Notice that the left-hand side includes the probability $w_p$ of
visiting this prefix conditional on the endpoint. Thus we can sum
directly over the fewer than $M$ prefixes, even if some have arbitrarily
small probability. Allowing for a bad endpoint gives
\[
 \E\norm{F_{L_j}(D)-f(H_j(D,L_j))}_\infty
 &\le 2\xi+M\big(12(M^{-4}+6t\xi)+\xi\big)\le M^{-2}.
\]
Finally, $W_{L_j}(A)=\E[F_{L_j}(D)\mid A,U]$, since $L_j$ is determined
by $A,U$. By \eqref{eq:close} and Jensen's inequality,
\[
 \E\norm{X^{(j)}-m_j}_\infty\le\tau+6t\xi+2\xi+M^{-2}\le2\tau .\qedhere
\]
\end{proof}

\subsection{Reading a Solution}

\begin{proposition}\label{prop:scan}
Suppose the game constructed above is played with both regrets at most
$\eps_0$ and $I(A;B)\le KS$. For some time $t$ in the construction,
\[
 \Prb_{A,U}\left(\min_p\norm{X_p(A,U)-f(X_p(A,U))}_\infty\le1/8\right)
       \ge 1-8\cdot42\tau>3/4 .
 \numberthis{eq:success}
\]
\end{proposition}
\begin{proof}
By \Cref{lem:time}, one of the $S$ times satisfies $I(D;A\mid D')\le K$.
At this time, \Cref{lem:implement,lem:prediction} give a visited proposal
whose expected maximum error is at most $42\tau$. Apply Markov's
inequality. The minimum over all prefixes can only decrease the error.
\end{proof}

In particular, given $A$ we try every time, shift and prefix. For each
we form the proposal from the bits in \eqref{eq:shift} and check its
error directly using the circuit. As soon as a proposal passes, we
apply \Cref{lem:pure}. We never need to identify the time in
\Cref{prop:scan}, compute a conditional probability, or even determine
which prefixes were visited.

\section{Zero-One Payoffs and the Proof of the Main Theorem}\label{sec:binary}

It remains to implement the comparisons using only zero-one payoffs and
to account for the dependence of the accuracy on the final input length.
One might try to add an independent random label to each type and use
the labels to round the payoffs. The issue is that a player can choose
her action as a function of her label. We will ensure small error for
every pair of sets of labels on which the two players take given actions.

\begin{lemma}\label{lem:binary}
Let $q$ be a prime. From a symmetric game as in \Cref{sec:prelim} with
$n$ types per player one can construct a symmetric zero-one game with
$nq^2$ types per player, still independent and uniform. There is a
randomized projection of each player's pure strategy to a pure strategy
of the original game. Applied independently to the two recommendations
of any joint law, it increases each regret by at most $10/\sqrt q$ and
does not increase mutual information. The construction and projection
of explicit lists take polynomial time in $q$ and the input lengths.
\end{lemma}
\begin{proof}
Append to each type an independent uniform label in $\mathbb F_q^2$,
where $\mathbb F_q$ is the field of integers modulo $q$. For own label
$(a,b)$ and opposing label $(c,e)$, replace a payoff $v$ by
\[
              \one\{(ac+b+e)\bmod q<\lfloor qv\rfloor\}.
              \numberthis{eq:field}
\]
Both players use this rule in their own order.

\paragraph{Error on a rectangle.}
Fix $v$, put $p=\lfloor qv\rfloor/q$, and write $G_{a,b}(c,e)$ for
the bit in \eqref{eq:field} minus $p$. For fixed $a,b$ this function
has mean zero under the uniform choice of $c,e$. For $a\ne a'$ the
two affine forms $ac+b+e$ and $a'c+b'+e$ are independent and uniform
over $\mathbb F_q$, since their coefficient matrix is invertible. Hence
$\E_{c,e}[G_{a,b}(c,e)G_{a',b'}(c,e)]=0$ for distinct slopes.
For any set $E$ of own labels it follows that
\[
 \E_{c,e}\left(\E_{a,b}[\one\{(a,b)\in E\}G_{a,b}(c,e)]\right)^2
 \le\Prb(a=a')=1/q ,
\]
where $(a',b')$ is an independent copy of $(a,b)$. Indeed, expand the
square and use $\abs{G_{a,b}}\le1$ for terms with equal slopes.
By Cauchy--Schwarz, multiplying the inner expectation by the indicator
of any set $F$ of opposing labels and averaging gives absolute value
at most $1/\sqrt q$. Replacing $p$ by $v$ adds at most
$\Prb(E\times F)/q$, with probability taken under the independent
uniform labels.

\paragraph{Projection.}
Given a strategy $\widetilde a$, draw one uniform label $z$ and return
the strategy $i\mapsto\widetilde a(i,z)$. Use the \emph{same} label
at every type of this player. This leaves only $q^2$ possible projections of each
recommendation, all of which we can try. Draw the other player's label independently.
For a fixed pair of expanded strategies and original types, each of the
four action pairs occurs on a rectangle of labels. The four rectangles
partition the label space, so the expanded payoff differs from the
expected original payoff after projection by at most
$4/\sqrt q+1/q\le5/\sqrt q$. Averaging over the types and strategies
preserves the bound.

Consider any deviation from the projected recommendation. In the
expanded game the player can privately sample her projection, apply
the deviation, and use the resulting action at each original type
for every label. Projecting this new strategy gives the intended
deviation with certainty. The opponent's projection uses independent
randomness. Thus the payoff comparison applies both before and after
the deviation, at a total cost of $10/\sqrt q$. Randomized deviations
cannot improve on the best deterministic deviation. Finally, independent
local randomizations cannot increase mutual information by data processing.
For a list, enumerate all $q^4$ pairs of labels per record.
\end{proof}

\subsection{Parameters and Size of the Reduction}\label{sec:size}

Recall that $n$ denotes the number of types before expanding the game
and $\eps_0$ is given by \eqref{eq:eps0}. Choose a prime $q$ within a
constant factor of, and at least,
\[
               \max\left\{(20/\eps_0)^2,(2/\eps_0)^{1/\alpha}\right\}.
\]
Such a prime can be found by Bertrand's postulate and trial division.
For rational $\alpha$ the lower bound can be tested by taking integer
powers. Since the final input length $N$ is at least $q$, we have
\[
                     N^{-\alpha}+10/\sqrt q\le\eps_0 .
                     \numberthis{eq:precision}
\]

We give the size calculation explicitly, because the order in which
we fix the parameters matters. For a constant $C_\alpha$
depending only on $\alpha$, the construction and the scan take time
at most $M^{C_\alpha}$ and
\[
              S\le\log N\le C_\alpha S,
       \qquad S=Kg^2\lceil\log(d(g+1)^2)\rceil,\qquad M=2^S .
       \numberthis{eq:size}
\]
In particular, $C_\alpha$ is independent of $K$.
To check this, there are $S$ lengths, fewer than $M$ prefixes per
length, and at most $M^{25}$ conditional means along each walk.
Each averaging step uses $1/\xi=M^{40}$ comparisons per scalar.
For each length and prefix there are $Jgd$ proposal bits and at most
$J(1+gd)(1+M^2)$ types for the Boolean tests, counting a separate
copy of each clause per output. There are $d+1$ scalars per prefix
on the return walk and $d$ in the first walk. Thus the number of
types is bounded by a fixed power of $M$ and is at least $M^{40}$.
The coefficients of each test have $O(\log M)$ bits, since the
averages within a test have common denominators bounded by fixed
powers of $M$. Generating the clauses takes polynomial time in $M$,
as $2^{6g}$ is constant. By \eqref{eq:eps0} the reciprocal of $\eps_0$
is polynomial in $M$, and hence so is $q$ for fixed $\alpha$. This
proves \eqref{eq:size}, including the time to write the entire table.

\subsection{Putting the Reduction Together}

\Cref{alg:read} gives the full decoding procedure. It uses only the
answers to the proposal comparisons in \eqref{eq:shift}. In particular, it can
be run on an arbitrary string of the right length, whether or not that
string is in the support of an equilibrium.

\begin{algorithm}[H]
\caption{Recovering a circuit labeling from one recommendation}\label{alg:read}
\begin{algorithmic}[1]
\Require The circuit, the construction parameters and Alice's expanded strategy $\widetilde A$.
\For{each label $z\in\mathbb F_q^2$}
  \State Set $A_i\gets\widetilde A(i,z)$ for each original type $i$.
  \For{each walk length $t$ in \eqref{eq:parameters} and shift $u\in\{0,\ldots,J-1\}$}
    \For{each string $p$ of fewer than $T$ records}
       \State Form $x$ by averaging the $g$ bits in \eqref{eq:shift} for each wire at $(t,u,p)$ in $A$.
       \If{$\norm{x-f(x)}_\infty\le1/8$}
         \State \Return the labeling given by \Cref{lem:pure}.
       \EndIf
    \EndFor
  \EndFor
\EndFor
\State \Return failure.
\end{algorithmic}
\end{algorithm}

\begin{repeatthm}{thm:decode}
\decodestatement
\end{repeatthm}
\begin{proof}
Choose $K=\lceil cC_\alpha\rceil$. This is a constant, so
$M\le(2d(g+1)^2)^{Kg^2}$ is polynomial in $d$. Equivalently one may
double $K$ from one until $N^c\le M^K$, which holds by this choice
of $K$. Only the final game is submitted to the solver.

Write $(\widetilde A,\widetilde B)$ for the recommendations in the
zero-one game and $(A,B)$ for their independent projections. By
\Cref{lem:binary} and \eqref{eq:precision}, the projected regrets are at
most $\eps_0$, and
\[
             I(A;B)\le I(\widetilde A;\widetilde B)\le c\log N\le KS .
\]
By \Cref{prop:scan} a uniform projection label for Alice and a uniform
shift give a passing proposal with probability greater than $3/4$
over the recommendation and these choices. Enumerating all choices
in \Cref{alg:read} can only increase the probability of success. A candidate is
returned only after the error check required by \Cref{lem:pure}. No probabilities or Bob strategies are
needed.
\end{proof}

\begin{repeatthm}{thm:main}
\mainstatement
\end{repeatthm}
\begin{proof}
Membership follows from \Cref{prop:member} for the restricted games and
from the general membership argument in \Cref{sec:prelim} otherwise. Fix a polynomial bit bound
$b\ge b_0$ and choose an integer $c$ with $b(N)\le N^c$ for $N\ge2$.
Any valid list has at most $N^c$ distinct Alice recommendations, so
$I(A;B)\le\Ent(A)\le c\log N$ in the final game. Running the algorithm
of \Cref{thm:decode} on each of these strategies must recover a valid
circuit assignment. This is a deterministic many-one reduction.
An exact NFCE satisfies the same regret requirement, so the reduction
also proves hardness for exact equilibrium.
\end{proof}

\begin{corollary}\label{cor:sym}
For symmetric games as in \Cref{prop:member}, the completeness result
continues to hold if the output distribution
is required to be invariant under exchanging the two players.
Without an announced output bound, a polynomial-time algorithm printing
any explicit list at either accuracy exists if and only if
$\PPAD\subseteq\FP$.
\end{corollary}
\begin{proof}
The output in \Cref{prop:member} has the required symmetry, and the
reduction accepts every valid list. For the second claim, the running
time bounds the length of any printed answer. The converse follows
from membership for exact search.
\end{proof}

\section{How Much of an Equilibrium Is Needed?}\label{sec:partial}

For the rest of the paper, unless specified otherwise, the games are
symmetric with independent uniform types, two actions, and zero-one
payoffs. We use $n$ for the number of types per player in the final
game, $N$ for the bit length of its table description, and $\alpha>0$
for any fixed rational number. We use tildes again when distinguishing
the expanded game from its projection.

So far the algorithm has used one actual recommendation. We now show
how to recover the relevant bits even when the output need not contain
any strategy in the support of the equilibrium. The key is that the
comparison bits at the chosen time are predictable as a single string.
We can recover them simultaneously from the probabilities of individual
actions in a component.

Suppose a random variable $Y$ selects a component of a mixture and
the players' recommendations are independent conditional on $Y$.
We allow arbitrary dependence across the type bits of each player.
The mediator draws the two strategies according to this mixture.
The players only observe their respective strategies. In particular,
the equilibrium conditions apply to the mixture, and the components
need not themselves be equilibria.

\begin{definition}\label{def:compatible}
For a component $y$ of positive probability, let
$p_{yi}=\Prb(A_i=1\mid Y=y)$. A vector $b\in\{0,1\}^n$ is
\emph{compatible} with component $y$ for Alice if for every type $i$,
\[
          p_{yi}\le1/4\ \Longrightarrow\ b_i=0,\qquad
          p_{yi}\ge3/4\ \Longrightarrow\ b_i=1.
\]
A list of vectors \emph{covers} a component if at least one vector in
the list is compatible with it.
\end{definition}

For instance, if Alice's strategy in a component is uniform on
$100,010,001$, coordinatewise majority gives $000$. This is compatible
even though it occurs with probability zero. Thus trying the supplied
vectors in \Cref{thm:decode} requires an additional argument.

\begin{theorem}\label{thm:partial}
Fix an integer $c\ge1$. On the games of \Cref{thm:main}, the following
task is $\PPAD$-hard. Output at most $N^c$ bit vectors for Alice such
that, for some $N^{-\alpha}$-approximate NFCE represented as a mixture
of at most $N^c$ product distributions, they cover components of total
probability at least $1/4$. The result also holds for exact NFCE.
The mixture, the probabilities and Bob's strategies may all be omitted.
\end{theorem}

The same mixture must witness the entire answer. It may have arbitrary
real probabilities. In particular, the theorem applies if one compatible
vector is returned for each component. The task always has a solution,
since the independent equilibrium in \Cref{prop:member} uses only one
product distribution.

\begin{proof}
Consider the reduction of \Cref{thm:decode}. Let $(\widetilde A,\widetilde B)$
have the witnessing law in the zero-one game and let $A,B$ be their
independent projections.
By conditional independence,
$I(\widetilde A;\widetilde B)\le\Ent(Y)\le c\log N$.
Fix a time satisfying \eqref{eq:success}. Let $z$ be the independent
label used to project Alice's recommendation. For the common shift $U$,
write $C=C(A,U)$ and $C'=C(A',U)$, where $A'$ is a fresh draw given
$B$. By \Cref{lem:bits}, $\Prb(C\ne C')=\rho\le M^{-9}$.

\paragraph{The entire string is predictable.}
Let $\mu$ and $\nu$ denote the conditional probability vectors of $C$
given $(Y,z,U)$ and $(B,U)$, respectively. Given $(Y,z,U)$, the string
$C$ is independent of $B$. Hence $\nu=\E[\mu\mid B,U]$ coordinatewise.
Conditional on $(B,U)$ the two strings $C,C'$ are independent draws
from $\nu$. The probability that two independent draws from a law
$\nu$ agree is $\sum_s\nu(s)^2$. Jensen's inequality gives
\[
             \E[1-\mu(C)]
    = \E[1-\norm{\mu}_2^2]
    \le \E[1-\norm{\nu}_2^2]=\rho .
    \numberthis{eq:collision}
\]

\paragraph{Recovering the string from a compatible vector.}
Given $Y,z,U$, each position of $C$ is one bit of $\widetilde A$ at a
specified expanded type. Its probability of being one is exactly the
component marginal at that type, since $z,U$ are independent of the
expanded recommendations. Whenever $\mu(C)\ge3/4$, every bit of this
particular string has conditional probability at least $3/4$ of taking
its realized value. Thus \emph{every} compatible vector, restricted to
the types selected by $z$ and the positions of the string, agrees with
$C$ simultaneously. By \eqref{eq:collision}, the exceptional event
$\mu(C)<3/4$ has probability at most $4\rho$.

The probability that the component is covered, its comparison string
is recovered, and the string contains a passing proposal is therefore
at least
\[
                   1/4-4\rho-8\cdot42\tau>0 .
\]
Try each vector in the answer at all labels, times, shifts and prefixes,
checking each proposal as before. One of them must succeed.
\end{proof}

\begin{corollary}[Mixtures of product distributions]\label{cor:mixture}
Computing an exact or $N^{-\alpha}$-approximate NFCE as a mixture of at
most $N^c$ product distributions is $\PPAD$-hard whenever one can recover
Alice's conditional action probabilities for each component to additive
error $1/8$ in polynomial time. In particular, this holds for mixtures
in which, conditional on the component, all type bits are independent
Bernoulli variables with specified rational parameters.
\end{corollary}
\begin{proof}
Round each estimate at $1/2$. The resulting vectors are compatible in
the sense of \Cref{def:compatible}. For existence in the Bernoulli
representation, sample all bits independently with the probabilities
given by the symmetric Nash equilibrium of \Cref{prop:member}.
\end{proof}

\begin{corollary}[One bit per type]\label{cor:nash}
It is $\PPAD$-hard to output a single compatible vector for Alice for
some Bayesian Nash equilibrium. This remains true if the vector may
correspond to any $N^{-\alpha}$-Bayesian Nash equilibrium.
\end{corollary}
\begin{proof}
Use a single product component and the equality between swap regret
and best-response gain under independent play.
\end{proof}

The bits in \Cref{thm:partial} refer to individual components. For a
general correlated law the theorem does not assert hardness for one
vector obtained by rounding the unconditional marginal. Also, for these
partial descriptions we prove hardness only. The reduction verifies the
recovered circuit labeling directly. It does not require verification
of the existence of a hidden equilibrium witnessing the supplied vectors.

\section{Continuous Recommendations and Learning}\label{sec:learning}

\subsection{Correlated Equilibrium on the Hypercube}

Consider the game with strategy set $[0,1]^n$ and payoffs $u(x,y)$ and
$u(y,x)$ as in \Cref{sec:prelim}. We use the same explicit zero-one
table to describe the game. A recommendation is now a point of the cube.
A player observes the entire point and may replace it by any other
point as a function of the recommendation. We measure the maximum
expected gain as in \eqref{eq:regret}.

\begin{corollary}\label{cor:cube}
Computing a correlated equilibrium of the above symmetric two-player
games on the cube is $\PPAD$-complete for exact equilibrium and for
expected swap regret at most $N^{-\alpha}$ per player. Outputs are
lists of rational points and rational weights with any sufficiently
large fixed polynomial bit bound. One may additionally impose any
positive polynomial bound on the support size, including one.
\end{corollary}
\begin{proof}
The fixed point of \Cref{prop:member} gives a one-point answer.
To verify any list, group equal recommendations and maximize the
conditional payoff for each group. This is an affine maximization on
the cube, solved by inspecting the sign of each coefficient.

For hardness, let $(X,Y)$ have the listed law. Conditional on the
pair of points, independently draw $A\sim D_X$ and $B\sim D_Y$ using
the threshold distributions of \Cref{prop:member}. By affinity the
expected payoff is unchanged. For any deviation $\phi$ on Alice's
pure strategies, set $g(x)=\E_{a\sim D_x}[\phi(a)]\in[0,1]^n$. Then
\[
               \E[u(\phi(A),B)\mid X,Y]=u(g(X),Y).
\]
Hence every deviation gain on the bit recommendations is attainable
on the cube. The same is true for Bob. The bit distribution is a mixture
of products with one component per listed pair, and its conditional
means for Alice are exactly the listed $X$ vectors. Rounding them at
$1/2$ and applying \Cref{thm:partial} proves the result.
\end{proof}

\subsection{Polytope Swap Regret}

For $x\in[0,1]^n$ let $\mathcal D(x)$ be the set of distributions on
$\{0,1\}^n$ with mean $x$. Given a sequence $(x_s,y_s)_{s=1}^m$ of
pairs of points of the cube, define Alice's average \emph{polytope
swap regret} following \citet[Section 4.3]{mansour} by
\[
 R_A=\min_{\mu_s\in\mathcal D(x_s),\ s\in[m]}
        \max_{\phi:\{0,1\}^n\to\{0,1\}^n}
 \frac1m\sum_{s=1}^m
      \E_{a\sim\mu_s}\big[u(\phi(a),y_s)-u(a,y_s)\big].
 \numberthis{eq:poly}
\]
Define $R_B$ by interchanging the roles. The same deviation $\phi$ is
used across rounds. Each $\mu_s$ can be chosen separately and the
minimization can use the entire sequence. In particular, even if we
know a small-support decomposition of every $x_s$, those decompositions
need not attain the minimum.

\begin{theorem}\label{thm:learn}
For every fixed integer $c\ge1$, computing a sequence of rational pairs
$(x_s,y_s)_{s=1}^m$ with $1\le m\le N^c$ and
$R_A,R_B\le N^{-\alpha}$ is $\PPAD$-hard for any sufficiently large
fixed polynomial bit bound on the output. No decompositions need to be
returned. The result holds even for the task of producing just one
sequence $(x_s)_{s=1}^m$ with $R_A\le N^{-\alpha}$ against $y_s=x_s$.
\end{theorem}
\begin{proof}
Choose minimizing decompositions $\mu_s,\nu_s$ for the two players.
They exist by compactness, since the maximum of finitely many continuous
functions is continuous. Consider the distribution of pure strategies
\[
                         \frac1m\sum_{s=1}^m\mu_s\otimes\nu_s .
\]
For a fixed deviation $\phi$ its gain for Alice is exactly the expression
inside the maximum in \eqref{eq:poly}. Indeed, in component $s$ the
opponent's recommendation is independent and has mean $y_s$. Taking
the maximum gives regret $R_A$. Simultaneously the same distribution
gives Bob regret $R_B$. Thus it witnesses an approximate NFCE with
$m$ product components. The given $x_s$ rounded at $1/2$ supply one
compatible vector per component in \Cref{thm:partial}, without computing a single
minimizer. For diagonal play, symmetry gives $R_A=R_B$. Repeating a
symmetric Nash point shows existence even for a single round.
\end{proof}

The decoding time is polynomial in the game and the actual rational
description returned. The proof works even
with no bound on the bit lengths of the rational entries, provided
the number of rounds satisfies the stated bound. This is a hardness
result for \emph{producing} the sequence, even offline.

\begin{corollary}\label{cor:play}
Suppose the rational strategy vectors played in each round are observable.
A deterministic self-play procedure attaining average polytope swap
regret at most $\eps$ for both players in time and rounds polynomial
in $N,1/\eps$ would imply $\PPAD\subseteq\FP$. A randomized procedure
with polynomial expected running time and expected number of rounds,
and with $\E[R_A],\E[R_B]\le\eps$ for the realized sequence, would
give zero-error expected polynomial-time algorithms for all problems
in $\PPAD$.
\end{corollary}
\begin{proof}
Run the procedure at $\eps=1/(8N)$. For a deterministic procedure
apply \Cref{thm:learn} with $\alpha=1$ and $c$ large enough for the
round bound. In the randomized case cap the time and rounds at eight
times their respective polynomial expectation bounds, and fix $c$ using
the capped bound before constructing the game. Each cap is exceeded
with probability at most $1/8$. For each player the probability that
the realized average regret exceeds $1/N$ is at most $1/8$ by Markov's
inequality. With probability at least $1/2$ none of these four events
occurs. Decode and verify the circuit solution, repeating independently
on failure.
\end{proof}

This consequence uses the constraint that the mean must be preserved
in each round in \eqref{eq:poly}. A decomposition of the average joint
profile, as in profile swap regret \citep{profile}, need not have this
property. The argument also allows convergence with a slower dependence
on $1/\eps$.

\section{Sampling and Marginal Probabilities}\label{sec:access}

We next give conditions under which the information bound in
\Cref{thm:decode} holds and consider two ways of accessing Alice's
recommendation. Unless stated otherwise, the recommendations in this
section are those in the final zero-one game.

\begin{proposition}\label{prop:rank}
Let $\Gamma$ be the joint probability matrix of $(A,B)$. Each of the
following conditions implies $I(A;B)\le c\log N$.
\begin{enumerate}
\item The ordinary real rank of $\Gamma$ is at most $N^c$.
\item The strategies are independent conditional on a signal $Y$ of
entropy at most $c\log N$.
\item A two-party binary communication protocol generates the two
strategies with independent private randomness, at most $b$ shared
uniform bits and at most $\ell$ communicated bits, where $b+\ell\le
c\log N$.
\end{enumerate}
\end{proposition}
\begin{proof}
For the first claim we include a short proof of the rank bound of
\citet[Theorem 4.1]{rankinfo}. Write $\pi,\nu$ for the two marginals
and omit zero rows and columns. Set $D_{ab}=\Gamma_{ab}/\sqrt{\pi_a\nu_b}$.
For any vector $x$, put $v_b=x_b/\sqrt{\nu_b}$. Then
\[
 \norm{Dx}_2^2=\E\left[(\E[v_B\mid A])^2\right]\le\E[v_B^2]=\norm{x}_2^2.
\]
Thus all singular values of $D$ are at most one. Jensen's inequality
and invariance of rank under invertible diagonal scaling give
\[
 I(A;B)=\E\log\frac{\Gamma_{AB}}{\pi_A\nu_B}
       \le\log\sum_{a,b}D_{ab}^2
       \le\log\rank D=\log\rank\Gamma .
\]
Here the sum of squared entries equals the sum of squared singular values.

The second claim follows by data processing. For the last, condition
on the shared bits and the complete transcript. Once previous messages
are fixed, each message restricts only the private randomness of its
sender. The compatible pairs of private random strings therefore form
a Cartesian product. Thus the outputs are conditionally independent.
For each shared string the protocol tree has at most $2^\ell$ leaves,
so the conditioning signal has entropy at most $b+\ell$.
\end{proof}

\begin{corollary}\label{cor:sample}
Under the hypotheses of \Cref{thm:decode}, a single draw from a law
within total variation $1/4$ of Alice's marginal allows recovery of a
verified solution with probability greater than $1/2$. Independent
repetition gives a zero-error procedure with fewer than two draws in
expectation.
\end{corollary}
\begin{proof}
Total variation bounds the change in the probability of the set of
strategies on which the algorithm of \Cref{thm:decode} succeeds.
The circuit assignment can be checked directly.
\end{proof}

The distance here is to the marginal of an equilibrium satisfying the
regret and information requirements. Sampling from a short program
alone need not imply either property.

\subsection{Deterministic Recovery from Probability Queries}

A \emph{cylinder query} specifies any subset of Alice's types and a
bit for each type in the subset. It asks for the probability that all
the specified bits occur together. The answer may be a rational estimate
within the requested additive tolerance, of polynomial encoding length.

\begin{proposition}\label{prop:query}
Under the hypotheses of \Cref{thm:decode}, one can recover a circuit
solution deterministically with polynomially many cylinder queries of
inverse-polynomial tolerance and polynomial additional work. If a rank
bound $\rank\Gamma\le r\le N^c$ is known, tolerance $1/(8r)$ suffices.
\end{proposition}
\begin{proof}
Use $A,B$ for the projected recommendations for the remainder of this
proof. A query on $A$ is the average of $q^2$ queries on the expanded
strategy, one for each common projection label. This preserves additive
accuracy. Projecting multiplies the probability matrix on the two sides
by stochastic matrices, so its rank cannot increase.

Fix a successful time as in \eqref{eq:success}. Let $C=C(A,U)$ have
length $m\le M^2$ and let $C'=C(A',U)$ for a fresh draw given $B$.
We first show that for some shift $u$ there is a string $s$ containing
a passing proposal and having probability
$\Prb(C=s\mid U=u)\ge b$ for an inverse-polynomial $b$.

\paragraph{A string of large probability.}
The two strings are conditionally independent given $B,U$, and by
\eqref{eq:stable} they disagree with probability $\rho\le M^{-9}$.
Let $h_2(p)=-p\log p-(1-p)\log(1-p)$ denote binary entropy with
$0\log0=0$. We have
\[
 \Ent(C\mid B,U)=\Ent(C\mid C',B,U)
       \le h_2(\rho)+\rho m\le1 .
\]
Indeed, reveal first whether the strings disagree and, only in case
of disagreement, reveal the $m$ bits of $C$. As $C$ is determined by
$A,U$, data processing and independence of the shift give
$I(C;B\mid U)\le I(A;B)\le c\log N$. Hence $\Ent(C\mid U)\le1+c\log N$.
By Markov's inequality, with probability at least $3/4$ the realized
string has conditional mass at least $b=2^{-4}N^{-4c}$, since the
expected negative logarithm of that mass is $\Ent(C\mid U)$.
Combining this with \eqref{eq:success} proves the claim.

\paragraph{Improvement with a rank bound.}
For a fixed shift $u$, let $G$ be the joint probability matrix of
$(C,C')$ and $L$ that of $(C,B)$, both conditional on $U=u$.
With $\nu$ the marginal of $B$ and null columns removed, we have
\[
                 G=L\operatorname{diag}(\nu)^{-1}L^\top .
\]
This follows by conditional independence, and $\rank G\le\rank L\le r$
since forming $C$ groups rows of the projected probability matrix.
Keep the indices $s$ with $G_{ss}>\Prb(C=s\mid U=u)/2$. Their principal
submatrix is strictly diagonally dominant and hence nonsingular. Indeed,
in a nonzero vector in its kernel a coordinate of largest absolute
value would contradict the corresponding row inequality. Thus at most
$r$ indices are kept. For every omitted index at least half its mass is
off the diagonal, so the omitted mass averaged over shifts is at most
$2\rho$. Among the indices kept at each shift the total mass of strings
with probability below $b=1/(2r)$ is at most $1/2$. Since
$2\rho+1/2+8\cdot42\tau<1$, a passing string of mass at least $b$
still exists.

\paragraph{Finding the string.}
Try every time and shift. Starting with the empty bit string, extend
each surviving bit string by both possible bits. Query the probability
of each extension being the initial segment of $C$ at this shift to
accuracy $b/4$, and retain estimates at least $3b/4$. These are cylinder
queries since $C$ consists of actual recommendation bits. Every initial
segment of a string of mass at least $b$ survives, and each survivor
has mass at least $b/2$. There are at most $2/b$ survivors per depth,
or $4r$ in the rank case. Test all surviving complete strings.
\end{proof}

For example, suppose a polynomial-size hidden Markov model with rational
parameters generates the marginal, one bit per type in a known order.
At each position multiply each state mass by the probability of the
required bit, or by one if the position is unrestricted. Propagate the
masses by the transition matrix. Summing the final masses gives the
cylinder probability. This implements the queries in polynomial time.
The information requirement on the underlying joint law still applies.

\section{Output Length and Running Time}\label{sec:time}

\subsection{An Oracle with No Announced Output Bound}

The many-one reduction fixes the polynomial output bound before
constructing the game. We next show how to proceed if an oracle returns
an arbitrary finite list and no bound is known. We count the cost of
reading the replies.

\begin{proposition}\label{prop:adaptive}
There is an algorithm for $\PC$ using an oracle returning any finite
explicit exact or $N^{-\alpha}$-approximate NFCE list on the games of
\Cref{thm:main}. It makes $O(1+\log\log(d+2))$ calls and its own work
is polynomial in the input length and the total number of returned bits.
If every reply has at most $N^c$ bits, the number of calls is also
$O_\alpha(1+\log\log(c+2))$ and the work is polynomial in $d$ for fixed $c$.
\end{proposition}
\begin{proof}
Start with $K=1$. Write $S_K,M_K$ for the parameters of \eqref{eq:size}.
Build the game, query the oracle and try all listed Alice recommendations,
including all projection labels. If a reply has at least $3^d$ bits we
can simply enumerate the ternary labelings of the circuit.

If the scan fails, \Cref{prop:scan,lem:binary} imply that the mutual
information in the reply exceeds $KS_K$. Each marginal entropy is at
least the mutual information. Thus the reply contains more than
$2^{KS_K}=M_K^K$ distinct strategies on each side. Set $K'=2K^2$ and
repeat. Since $S_K$ is linear in $K$, we have $M_{K'}=M_K^{2K}$.
The next game costs at most $M_K^{2KC_\alpha}$ to construct, which is
polynomial in the preceding reply length with exponent independent of
the round. The first game is polynomial in $d$.

In round $r$, starting at zero, $K=2^{2^r-1}$. Once $KS_K\ge d\log 3$,
failure would already permit enumeration. With a polynomial output bound
the scan must succeed by $K\ge cC_\alpha$. These give the two call bounds.
\end{proof}

\subsection{A Conditional Tradeoff between Time and Information}

Only in this subsection, assume that for some $\delta>0$ there is no
deterministic $2^{O(d^\delta)}$-time algorithm for $\PC$ on $d$ wires.
It suffices that some problem in $\PPAD$ has such a lower bound in its
input length, since polynomial reductions change the exponent by at
most a constant factor. This hypothesis is stronger than
$\PPAD\not\subseteq\FP$.

For sufficiently large $N$ put $L(N)=(\log N)^2/\log\log N$.
\begin{theorem}\label{thm:time}
Under the above hypothesis, for every fixed $p\ge1$ there is a constant
$a=a(p,\alpha,\delta)>0$ such that no deterministic algorithm running
in time $2^{O((\log N)^p)}$ always outputs an explicit
$N^{-\alpha}$-approximate NFCE with $I(A;B)\le aL(N)$ in the games of
\Cref{thm:main}. The same holds for exact NFCE, and with the logarithm
of the rank or the logarithm of the number of product components in
place of mutual information.
\end{theorem}
\begin{proof}
Choose a rational $\eta>0$ with $p\eta<\delta$ and take
$K=\lceil d^\eta\rceil$. The bounds in \eqref{eq:size} hold uniformly
in $K$. In particular,
\[
 \log N=\Theta_\alpha(K\log d),\qquad
 \log\log N=\Theta_{\eta,\alpha}(\log d),\qquad
 L(N)=O_{\eta,\alpha}(K^2\log d)=O_{\eta,\alpha}(KS).
\]
For $a$ sufficiently small the information in the output is at most
$KS$. The scan therefore succeeds. The construction, the alleged
algorithm and the scan of its entire output together take time
\[
          2^{O_{\eta,\alpha,p}(d^{p\eta}(\log d)^p)}=2^{o(d^\delta)} ,
\]
contradicting the hypothesis. The rank and mixture claims follow from
\Cref{prop:rank}.
\end{proof}

\begin{corollary}\label{cor:runtime}
Under the same hypothesis, for some $a_\alpha>0$ no deterministic
algorithm that prints an arbitrary explicit list solving either problem
runs in time $O(2^{a_\alpha L(N)})$. In particular, time $2^{o(L(N))}$
is ruled out.
\end{corollary}
\begin{proof}
Take $p=2$ in \Cref{thm:time} and $a_\alpha<a$. The logarithm of the
number of printed records is at most $a_\alpha L(N)+O(1)$ and bounds
the mutual information from above.
\end{proof}

For example, the weak exponential-time hypothesis for
\textsc{Unique End of Potential Line} of \citet[Conjecture 3.2]{ueopl}
suffices. This is a search problem in $\PPAD$ about a directed path
with increasing integer potential. On the conjectured family with
$m$ potential bits and polynomial input length in $m$, a reduction
to $\PC$ uses at most $m^b$ wires for some fixed $b$. An algorithm
in time $2^{O(d^{1/(2b)})}$ would solve that family in time
$2^{O(\sqrt m)}$ up to polynomial factors, contradicting the conjecture.
The reduction in \Cref{thm:main} uses no time hypothesis.

\section{Other Consequences}\label{sec:other}

\subsection{Extensive-Form Games}

An extensive-form game is described by a tree. Decision nodes of a
player are grouped into information sets, each specifying what that
player can distinguish when choosing an action. A pure plan specifies
an action at every information set. Perfect recall means that a player
never forgets her earlier observations and actions. Here an NFCE
recommends the entire plan before play and allows deviations that depend
on this plan.

\begin{corollary}\label{cor:efg}
For explicitly represented two-player perfect-recall extensive-form
games, finding an exact NFCE or one with expected swap regret at most
$N^{-\alpha}$ per player is $\PPAD$-complete for any sufficiently large
fixed polynomial output bit bound. Here $N$ denotes the tree's encoding
length. Hardness holds already when each player moves once and has two
actions at each information set.
\end{corollary}
\begin{proof}
For membership use \citet[Theorem 1 and Corollary 2]{upper}.
For each distinct recommended plan, the best-response dynamic program
of their Lemma~13 computes the maximum gain weighted by the probability
of that plan. Summing these gains verifies the expected-regret requirement.
For hardness, chance first selects a pair of types. Alice's information
set reveals just her type, and Bob's information set after Alice's move
reveals just his own type. Terminal payoffs are the table entries.
A pure plan is exactly a type-contingent strategy, and payoffs and
deviation gains coincide. The explicit tree has polynomial length in
the table length and lists a terminal for each type and action pair.
In particular, if the table length is $N_0$, the tree length is at
least $N_0^{1/2}$ for sufficiently large binary tables. Thus the tree
accuracy implies table accuracy $N_0^{-\alpha/2}$, and a fixed polynomial
bound in the tree length is polynomial in $N_0$. Apply \Cref{thm:main}.
\end{proof}

\subsection{Other Approximation Conventions}

Return to the binary Bayesian game, with $N$ again denoting the
encoding length of its explicit table. For each recommendation $a$ of
positive probability $\pi(a)$ define its conditional regret by
\[
             r(a)=\max_{a'}\E[u(a',B)-u(a,B)\mid A=a].
\]
Our requirement is $\sum_a\pi(a)r(a)\le N^{-\alpha}$, and similarly
for Bob. One can also bound each summand separately
\citep[Remark G.9]{fujii} or restrict the change to a single type.

\begin{corollary}\label{cor:accuracy}
Fix a positive integer $c$. On lists of at most $N^c$ records, each
of the following conditions
for both players suffices for the hardness reduction of \Cref{thm:main}.
\begin{enumerate}
\item $r(a)\le N^{-\alpha}$ for each positive-probability recommendation.
\item $\pi(a)r(a)\le N^{-(\alpha+c)}$ for every such recommendation.
\item For each deviation flipping just one type bit at one recommendation,
the unconditional gain is at most $N^{-(\alpha+c+1)}$.
\end{enumerate}
With support and bit bounds sufficient for \Cref{prop:member}, the
corresponding problems are also in $\PPAD$.
\end{corollary}
\begin{proof}
Average the first bound and sum the second over the at most $N^c$
recommendations. For the third, payoff is a sum over types. The best
replacement flips precisely the bits with positive gains, ignoring
ties. Sum over at most $N$ types and then over recommendations. Each
condition can be checked in polynomial time and the exact equilibrium
of \Cref{prop:member} satisfies all three.
\end{proof}

Why do the exponents in the last two bounds depend on $c$?
Suppose we only require $\pi(a)r(a)\le\eps$ and are free to use
as many records as we like. Put $m=\lceil 1/\eps\rceil$. If $m\le2^n$,
choose any $m$ distinct pure strategies and recommend the same strategy
to both players, uniformly over these choices. Each individual gain
is at most $1/m\le\eps$ because payoffs are in $[0,1]$. If $m>2^n$,
even the entire normal form has size polynomial in $1/\eps$ and $N$,
so one can solve the exact correlated equilibrium linear program.
Thus a fully polynomial-time scheme exists under the individual
unnormalized convention. The sum in \eqref{eq:regret} is essential to
\Cref{cor:fptas}.

\subsection{A Consequence for Local Search}

In the total search problem $\Tarski$, a circuit maps a finite
binary-encoded grid to itself. The goal is to find a fixed point or
two points $x\le y$ for which the circuit outputs violate this
coordinatewise order. Write $\PLS$ for the class of polynomial local
search problems and $\CLS$ for continuous local search. We only use
the characterization $\CLS=\PPAD\cap\PLS$ of \citet[Theorem 6.1]{cls}.

\begin{corollary}\label{cor:tarski}
Total $\Tarski$ reduces by a polynomial-time many-one reduction to
each problem of \Cref{thm:main}. A polynomial-time adaptive reduction
in the reverse direction, even for the restricted Bayesian games,
would imply $\PPAD=\CLS$.
\end{corollary}
\begin{proof}
Total $\Tarski$ belongs to both $\PPAD$ and $\PLS$
\citep[Theorem 3.2 and Corollary 3.4]{tarski}. The first inclusion
gives the forward reduction by \Cref{thm:main}. For the reverse
direction use closure of $\PLS$ under polynomial-time Turing reductions
\citep[Theorem 6.1]{closure}. Such a reduction would imply
$\PPAD\subseteq\PLS$, giving the claimed equality.
\end{proof}

\section{Discussion}\label{sec:end}

The distinction between finding a short equilibrium and proving that
one exists is particularly pronounced in these games. There always
exists an equilibrium in which the recommendations are independent.
Nevertheless, even a list with an arbitrarily large polynomial number
of product components is hard to compute. The proof uses the limited
information shared by the recommendations only to choose a walk length.
This leaves open what can be done with succinct representations that
allow large mutual information. For example, can one efficiently sample
an approximate NFCE to inverse-polynomial accuracy without any restriction
on the dependence of the recommendations?

A second question concerns the running time between a PTAS and an FPTAS.
Our elementary algorithm for independent types takes time
$N^{O(1/\eps^2)}$. The lower bound rules out polynomial dependence on
both parameters under the usual complexity assumption. It would be
interesting to obtain sharper bounds on the dependence on $1/\eps$
for binary games with independent types.

\bibliographystyle{unsrtnat}
\bibliography{refs}

\end{document}